\documentclass[aps,prl,twocolumn,superscriptaddress,showpacs,amsmath,amssymb]{revtex4-2}
\usepackage{graphicx}

\newcommand{\ud}{\mathrm{d}}

\begin{document}
\title{Platonic static Einstein's universe made of black holes}
\author{A.~Odrzywo\l{}ek}
\date{\today}
\affiliation{Institute of Theoretical Physics, Jagiellonian University, Krak\'ow, Poland}

\begin{abstract}
Einstein's (1917) Static Universe (now often abbreviated as ESU or SEU) was historically proposed as a cosmological solution without global expansion or a beginning. Its modern use is mainly as a toy-model to analyze various effects of the positive cosmological constant in GR, disentangled from expansion, usually inevitable due to the repulsive nature of $\Lambda>0$. However, the SEU requires matter, often in the form of dust or perfect fluid, with the energy-momentum tensor being external to pure relativistic theory and inserted by hand. Here we report an analog of the SEU in which ordinary matter has been entirely removed and replaced with black holes. 
This forms a static, spatially closed solution of the vacuum Einstein equations.
Black holes are placed at the vertices of regular polytopes inscribed in $S^3$. Six such regular polytopes exist, 4D counterparts of the five Platonic solids. Numerical solutions were found using AI-generated code with N=5, 8, 16 (tesseract), 24, 120 and finally 600 identical black holes. The last one agrees with the SEU in volume and total mass to about 1\%.
\end{abstract}

\maketitle

\paragraph{Introduction.}

Einstein believed initially that the Universe must be static and eternal. To his disappointment, General Relativity, which he created, allowed only for expanding or contracting solutions. Assuming this was a flaw in the formulation of the field equations, he introduced the cosmological constant $\Lambda>0$ \cite{Einstein1917}, which allowed him to construct a static solution, in which the attraction of matter in the form of dust balanced the repulsive force caused by $\Lambda$ on large scales. Once Hubble discovered the escape of the galaxies \cite{Hubble1929}, it became evident that a static solution is not a valid description of the cosmos we live in. Also, the value of the Hubble constant $H_0$ \cite{Hubble1929}, initially overestimated by almost an order of magnitude, made the size of the SEU small. Anyway, the model was quickly forgotten, being unstable even in the lowest, global mode \cite{Lemaitre1927,Eddington1930}. Einstein himself, according to \citet{Gamow1956}, called the introduction of $\Lambda$ his \textit{biggest blunder}.

However, once introduced, $\Lambda$ was not so easy to erase from science. Hoyle used its equivalent, the $C$-field, in his steady-state model \cite{Hoyle1948}. An erroneous early estimate of the deceleration parameter $q_0=2.5 \pm 1$ \cite{HoyleSandage1956}, while his model required $q_0=-1$, prolonged the ``$\Lambda$-winter'' in cosmology.  Now we know for certain that $\Lambda>0$ \cite{Riess1998,Perlmutter1999}, $q_0 = -0.53$, and the related standard cosmological model, $\Lambda$CDM, is established to high precision \cite{Planck2018}. What is the use of the SEU now, then? First, it is understanding the effects caused by $\Lambda>0$, by removing the usually present dynamics. For example, in large-scale structure formation, it is often unclear whether $\Lambda$-dominated giant underdensities known as cosmological voids and the cosmic web surrounding them are created mainly due to the expansion of space and gravitational collapse forming pancakes, filaments \cite{Tarnopolski} and galaxy clusters, or rather due to the snow-plough mechanism \cite{Krasinski} of matter being expelled from roughly static regions \cite{Odrzywolek2009}. In the SEU, expansion is not initially global, and we can study e.g. geodesics in such underdense holes, behaving like a negative Newtonian gravity source. Unfortunately, dust or a perfect fluid filling space uniformly causes side effects and raises questions whether the trajectory can indeed be assumed to be geodesic. Even in Newtonian gravity, allowing for orbits inside massive bodies causes weird effects, e.g. orbital solutions with inertial mass not equal \cite{Odrzywolek_3body} to gravitational mass! Therefore, a pure-GR vacuum equivalent with $T_{\mu \nu}\equiv 0$ would be welcome.

The existence of such solutions seems to be almost inevitable. For example, one can imagine two identical black holes of mass $m$ placed at some distance attracting each other, while $\Lambda>0$ provides a repulsive interaction canceling it exactly for some fine-tuned parameters. However, the asymptotic behavior of such a solution will likely not be equivalent to a static spacetime, but to the de Sitter one. Therefore, the naive expectation is that a larger number of such smaller black holes are required to fold up space making the solution both compact and static, exactly like the SEU. A solution with $N=2$ black holes sharing one cosmological horizon was already known \cite{Dias2023}. Recently it has been discovered with the aid of AI that the above expectation is not always true. Two new classes were found: black holes placed on a circle in October 2026 \cite{Ozuch,LiSun,BroderLafuente,ChuStern}, and on a line in December 2026 \cite{McCormick}. None of them approach the SEU as $N$ becomes large.

This short note presents the idea of a polytopic discrete $N$-BH closed universe, with numerical solutions to the vacuum Einstein equations confirming it. A static universe is created from $\Lambda>0$ and identical black holes placed at the vertices of highly symmetric polytopes inscribed in $S^3$. 
Six exist \cite{Coxeter,DurkClifton}, known since the 19th century \cite{Schlafli1901} with $N=5$, 8, 16, 24, 120 and 600 vertices. 
All of them seem to allow the formation of spatially closed static solutions, with a clear trend towards the SEU as $N$ increases.

\paragraph{Setup.}

We use $G=c=1$ and $\Lambda=1$ unless stated, so the dust Einstein Static Universe (ESU) has radius $R_E=\Lambda^{-1/2}=1$.

Consider a static vacuum universe with $\Lambda>0$ whose space is $S^3$ with $N$ black holes removed. Suppose the symmetry makes all horizons equivalent, and there is no cosmological horizon. Then every horizon has the same surface gravity $\kappa=|\nabla\alpha|$, where $\alpha$ is the lapse. It is finite at the horizon, and for Schwarzschild $\kappa = m/r^2$ at $r=2m$. Let us do the Wick rotation $t=i\tau$. Near a horizon $\alpha\approx\kappa\rho$, with $\rho$ the distance from it, so the metric behaves as $\ud\rho^2+\rho^2 \ud(\kappa\tau)^2$. This is a plane in polar coordinates $\rho, \varphi$, with the angle $\varphi  = \kappa\tau$. A full angle is $2\pi$, so $\tau$ must have the period $2\pi/\kappa$, otherwise we have an angle deficit and the horizon is the tip of a cone (conical singularity). The Kottler metric \cite{Kottler1918} has two horizons with different $\kappa$, so one period cannot fit both. Here it fits all horizons, and the Euclidean section is a smooth, closed Riemannian (${+}{+}{+}{+}$) 4-manifold $M$ satisfying the vacuum Einstein equations with $\Lambda>0$:
\[
  M \;\cong\; \#(N-1)\,(S^2\times S^2),\quad \chi(M)=2N,\;\; \mathrm{sign}(M)=0 .
\]
Here $\#(N-1)$ means $N-1$ copies joined by the connected sum: a ball is cut out of each and they are glued along the cuts. $\chi$ is the Euler characteristic: every horizon is a sphere and adds 2, everything else adds 0 \cite{GibbonsHawking1979}. The topological signature $\mathrm{sign}(M)$ vanishes because $M$ is its own mirror image, $\tau\to-\tau$ see \cite{EguchiGilkeyHanson1980,Scorpan2005}.
The converse is also true: if such a metric does not depend on $\tau$ and has no $\ud\tau\,\ud x^i$ terms, then $\tau=-it$ gives a static universe with $N$ black holes.

The spatial slice is $\Sigma=S^3\setminus\bigcup_{i=1}^N B_i$. Each $\partial B_i\cong S^2$ is a horizon, where $\alpha=0$. Put a circle of $\tau$ over every point of $\Sigma$ and close the holes with $N$ separate ($\sqcup$) caps, glued along the horizons:
\[
  M=(\Sigma\times S^1)\;\cup\;\bigsqcup_{i=1}^N (S^2\times D^2).
\]
\begin{itemize}
\item $N=1$: $M=S^4$, the empty Euclidean de Sitter space, with no black hole. Its single horizon is the cosmological one, at $r=\sqrt{3/\Lambda}$.
\item $N=2$: $M=S^2\times S^2$, the Euclidean Nariai space \cite{Nariai1950,Nariai1951}.
\item General $N$: $M\cong\#(N-1)(S^2\times S^2)$, simply connected, with $b_2=2N-2$.
\end{itemize}
Einstein's original universe has no compact Einstein Euclidean section. $S^3\times S^1$ has infinite $\pi_1$ (the group of loops that cannot be shrunk to a point; here one can wind around the $\tau$ circle $S^1$ any number of times), so by Myers' theorem \cite{Myers1941} it carries no metric with $R_{\mu\nu}=\Lambda g_{\mu\nu}$. The dust is essential there. The black holes close off the time circle. To put it simply, the black holes literally take over the role of the dust.

The ring metrics have one more symmetry: the rotation around the circle on which the black holes lie, like turning an inner tube about its own core \cite{ChuStern,LiSun}.

Four groups independently proved the existence of such metrics on $\#(N-1)(S^2\times S^2)$ for every $N\ge3$ \cite{Ozuch,LiSun,BroderLafuente,ChuStern}. Ozuch states explicitly that the Wick rotation gives static axisymmetric $\Lambda>0$ metrics with $N$ Killing horizons of equal surface gravity. These are exactly ESU analogues with $N$ black holes on a great circle.

$N=2$ is the Nariai \cite{Nariai1950,Nariai1951} solution $\mathrm{dS}_2\times S^2$, where $\mathrm{dS}_2$ is the two-dimensional de Sitter space: a static universe of two black holes, each acting as the other's cosmological horizon.

\paragraph{Simple estimates.}

 The Newtonian potential obeys $\nabla^2\Phi_g=4\pi\rho-\Lambda$. Using the Gauss law on $S^3$, which has no boundary, it integrates to $Nm=\Lambda V/4\pi$. With $V=2\pi^2R_E^3$ and $R_E=\Lambda^{-1/2}$ this gives $m\sqrt\Lambda=\pi/(2N)$. For a ring the mass per unit length is $\lambda=Nm/(2\pi R_E)=1/4$ for every $N$. That is exactly the critical cosmic-string density, where the deficit angle $8\pi\lambda$ reaches $2\pi$. Rings are therefore strongly nonlinear for every $N$. As $N\to\infty$ they do not approach the SEU: $M$ shrinks to a two-dimensional disk \cite{Ozuch}.

Another estimate comes from the static Lindquist--Wheeler cell \cite{LindquistWheeler1957}. Take a Kottler \cite{Kottler1918} cell $f=1-2m/r-\Lambda r^2/3$ with its boundary at the static radius $r_s=(3m/\Lambda)^{1/3}$. Replace each of the $N$ cells of an $S^3$ of radius $a$ by a ball of the same volume. Its angular radius $\chi_b$ obeys $2\chi_b-\sin2\chi_b=2\pi/N$. Matching the radius, $r_s=a\sin\chi_b$, and the slope, $\sqrt f=\cos\chi_b$, at the boundary gives
\[
  a=\Lambda^{-1/2}\quad\text{exactly},\qquad 9\Lambda m^2=\sin^6\chi_b .
\]
For $N=2$ ($\chi_b=\pi/2$) this is the Nariai limit $9\Lambda m^2=1$. For every $N\ge3$ the black holes are sub-extremal.

\begin{table*}[t]\centering\small
\caption{Polytope lattices and simple estimates of the black hole mass ($\Lambda=1$). $N$: number of black holes; polyhedron: the three-dimensional counterpart; lattice: the polytope with the black holes at its vertices; cell: the region closer to a given black hole than to any other; chambers: number of identical tetrahedra into which the mirrors cut $S^3$; $G$: symmetry group of the polytope; degrees: degrees of its invariant polynomials $I_a,I_b,I_c$; $d$: distance between nearest neighbours, measured along $S^3$ of radius $R_E$; $m_{\rm Gauss}=\pi/(2N)$: mass from the Gauss law; $m_{\rm LW}=\frac{1}{3}\sin^3\chi_b$: mass from the Lindquist--Wheeler cell. The ratio $2m/d$ compares the horizon radius with the distance to the nearest neighbour, i.e. it shows how crowded the universe is.}\label{tab:lattices}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{lrrrrccccccc}\toprule
$N$ & polyhedron    & lattice   & cell & chambers & $G$ & degrees &  $d$ & $m_{\rm Gauss}$ & $2m_{\rm Gauss}/d$ & $m_{\rm LW}$ & $2m_{\rm LW}/d$\\ \hline
5   & tetrahedron   & 5-cell    & tetrahedron & 120 & $A_4$ & 3, 4, 5 &  1.823 & 0.314 & 0.345 & 0.220 & 0.241\\
8   & octahedron    & 16-cell   & cube & 384 & $B_4$ & 4, 6, 8 &  1.571 & 0.196 & 0.250 & 0.154 & 0.196\\
16  & cube          & tesseract & tetrahedron & 384 & $B_4$ & 4, 6, 8 &  1.047 & 0.098 & 0.188 & 0.085 & 0.162\\
24  & none          & 24-cell   & octahedron & 1152 & $F_4$ & 6, 8, 12 &  1.047 & 0.065 & 0.125 & 0.059 & 0.112\\
120 & icosahedron   & 600-cell  & dodecahedron & 14400 & $H_4$ & 12, 20, 30 &  0.628 & 0.013 & 0.042 & 0.013 & 0.040\\
600 & dodecahedron  & 120-cell  & tetrahedron & 14400 & $H_4$ & 12, 20, 30 &  0.271 & 0.0026 & 0.019 & 0.0026 & 0.019\\
\end{tabular}
\end{table*}

\paragraph{Numerical method.}

The goal is a formulation without boundaries. Let $v_1,\dots,v_N\in S^3$ be the vertices and $x\in S^3$ any point, both written as unit vectors in $\mathbb{R}^4$. Then $c_i=x\cdot v_i=\cos\chi_i$, where $\chi_i$ is the angle between $x$ and $v_i$. Let every horizon sit at $c_i=c_h$. We write
\begin{equation}
\begin{aligned}
 \ud s^2&=\alpha^2\,\ud\tau^2+h_{jk}\,\ud x^j\ud x^k,\qquad \alpha^2=e^{\psi} Z,\\
 h_{jk}&=e^{\psi}\,\frac{\partial_j Z\,\partial_k Z}{4Z}+H_{jk},
\end{aligned}
\end{equation}
where $\alpha$ is the lapse, $x^j$ ($j,k=1,2,3$) are any three coordinates on $S^3$, and $Z$ is a fixed function on $S^3$ with the symmetry of the polytope and a simple zero on every horizon, for example
\[
 Z\propto\prod_i\bigl(1-e^{-(c_h-c_i)/\delta}\bigr)
\]
or, for small holes,
\[
 Z\propto\prod_i\Bigl(1-\frac{1-c_h}{1-c_i}\Bigr).
\]
Here $\delta$ is a numerical parameter, an artificial ``thickness'' of the horizon. The results must not depend on it or on $c_h$. $Z$ carries all the singular behaviour, so $\psi$ and $H_{jk}$ are smooth everywhere. With $Z=\rho^2$ the singular part is $e^{\psi}(\ud\rho^2+\rho^2\ud\tau^2)$, so every horizon is smooth and has $\kappa=1$ automatically. The mirrors, i.e. the symmetry planes of the polytope, cut $S^3$ into identical tetrahedra (chambers), from 120 for the 5-cell to 14400 for the 120-cell (Table~\ref{tab:lattices}, Fig.~\ref{fig:5cell}), and it is enough to solve the equations in one of them. The unknowns are the function $\psi$ and the symmetric tensor $H_{jk}$, both smooth across all mirrors.

\begin{figure*}
\raisebox{0.36\textwidth}{(a)}%
\includegraphics[width=0.4\textwidth]{fig_5cell_a.png}
\raisebox{0.36\textwidth}{(b)}%
\includegraphics[width=0.4\textwidth]{fig_5cell_b.png}
\caption{\label{fig:5cell}
The $N=5$ universe in stereographic projection of $S^3$. (a) Five identical black holes (black), the edges of the 5-cell (blue) and the cell of the central black hole (light blue). The black holes are drawn with equal size; the projection itself would enlarge those farther from the centre. (b) The central cell enlarged. The mirrors cut it into 24 chambers, one of which is shown in orange. This is the fundamental chamber used in the numerical code, covering only 1/120 of the total volume of the universe, see also column 5 of Table~\ref{tab:lattices}.
}
\end{figure*}

\paragraph{Basis.} Let $G$ be the symmetry group of the polytope. Any smooth function with this symmetry can be written in terms of three polynomials $I_a,I_b,I_c$, labelled by their degrees, which do not change under $G$. For $N=5$ they are simply $I_3=\sum_i c_i^3$, $I_4=\sum_i c_i^4$ and $I_5=\sum_i c_i^5$. The groups and the degrees of the polynomials are given in Table~\ref{tab:lattices}. We write
\[
 \psi=\psi^0+P_0,\qquad H_{jk}=H^0_{jk}+\sum_{n=1}^{6}P_n\,T^{(n)}_{jk},
\]
where $\psi^0$ and $H^0_{jk}$ describe the starting metric (see below), $P_0,\dots,P_6$ are polynomials in $I_a,I_b,I_c$, and $T^{(n)}_{jk}$ are the six tensors
\[
\begin{gathered}
 \hat g_{jk},\quad \nabla_j\nabla_k I_a,\quad \nabla_j\nabla_k I_b,\quad \nabla_j\nabla_k I_c,\\
 \partial_j I_a\,\partial_k I_a,\quad \partial_j I_b\,\partial_k I_b .
\end{gathered}
\]
Here $\hat g_{jk}$ is the metric of the unit $S^3$ and $\nabla_j$ its covariant derivative. The coefficients of the seven polynomials are the unknowns.
Any smooth symmetric tensor with the symmetry of the polytope can be written in this way. We checked numerically, for each group, that the six tensors are linearly independent everywhere except on the mirrors, where the symmetry itself removes two components of $H_{jk}$. No conditions on the mirrors have to be imposed. For the small holes of $N=120$ and $600$ the basis is extended by the same polynomials multiplied by powers of $q=\sum_i(1-c_h)/(1-c_i)$, which is sharply peaked at the holes.

\paragraph{Verification of numerical method against previously discovered solutions.} The code reproduces Nariai (area to $4\times10^{-5}$ at degree 24) and the 3-ring of Table~\ref{tab:ring} (to $1\times10^{-6}$ at degree 26). The 4- and 5-rings are converging to the values in Table~\ref{tab:ring} (area off by $6\times10^{-5}$ and $4\times10^{-4}$ at degrees 28 and 30).

\begin{table}[t]\centering\small
\caption{Rings of $N$ black holes, equally spaced on a great circle ($\Lambda=1$, $\kappa=1$), from a separate two-dimensional code. $N=2$ is Nariai. $A_H$: horizon area of one black hole; $\alpha_e$: lapse midway between neighbours; $\alpha_{\max}$: maximum lapse; $L$: proper distance between neighbouring horizons; $S_{\rm tot}=NA_H/4$.}\label{tab:ring}
\begin{tabular}{rccccc}\toprule
$N$ & $A_H$ & $\alpha_e/\alpha_{\max}$ & $V_3/2\pi^2$ & $L$ & $S_{\rm tot}$\\\hline
2  & 12.566371 & 1.0000 & 2.0000 & 3.1416 & 6.2832\\
3  & 6.683107 & 0.8099 & 1.7618 & 2.3100 & 5.0123\\
4  & 4.294212 & 0.6984 & 1.6225 & 1.8601 & 4.2942\\
5  & 3.054457 & 0.6231 & 1.5265 & 1.5730 & 3.8181\\
6  & 2.315089 & 0.5679 & 1.4541 & 1.3718 & 3.4726\\
8  & 1.497436 & 0.4909 & 1.3489 & 1.1054 & 2.9949\\
10 & 1.069087 & 0.4386 & 1.2738 & 0.9350 & 2.6727\\
12 & 0.812180 & 0.4002 & 1.2161 & 0.8155 & 2.4365\\\hline
\end{tabular}
\end{table}

\paragraph{Sanity checks of the numerics.}

Several checks of correctness for numerical algorithms were done (Table~\ref{tab:checks}).
Every solution was computed twice, with two values of $\delta$ (and of $c_h$ for $N\le24$). For $N=600$, where $Z$ does not contain $\delta$, two different starting metrics were used. This changes only the coordinates, so the horizon area $A_H$ must stay the same.
The flux identity $\Lambda\int \alpha\,\ud V_3=\kappa N A_H$ is not imposed, so it tests the solution globally.
The Gauss--Bonnet theorem for the horizon metric holds to $2\times10^{-5}$ or better.
Finally, the solutions were put back into the Einstein equations. A separate program takes only the values of the final 4-metric, computes the full 4D Ricci tensor by finite differences in other coordinates, and uses points outside the chamber where the equations were solved. For comparison, the starting metric, which is not a solution, gives large errors, as expected.
The 120-cell is the least accurate. The 12 test points of Table~\ref{tab:checks} lie away from the holes. Near its horizons, where the curvature is about $1.3\times10^5$, the residual reaches about $10$, i.e. $10^{-4}$ of the curvature (600-cell: $6\times10^{-3}$).

\begin{table}[t]\centering\small
\caption{Accuracy. Column 2: relative difference of $A_H$ between the two runs. Column 3: worst error of the flux identity. Column 4: error of the Einstein equations, $\max|R_{\mu\nu}-\Lambda g_{\mu\nu}|$, at 12 test points (in an orthonormal frame). Column 5: curvature, $\max(R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma})^{1/2}$, at those points.}\label{tab:checks}
\begin{tabular}{lcccc}\toprule
$N$ & $\Delta A_H/A_H$ & flux error & Einstein eqs. error & curvature\\\hline
5   & $1\times10^{-8}$ & $1\times10^{-8}$ & $9\times10^{-7}$ & 10\\
8   & $1\times10^{-8}$ & $1\times10^{-8}$ & $8\times10^{-7}$ & 18\\
16  & $1\times10^{-5}$ & $4\times10^{-6}$ & $7\times10^{-4}$ & 44\\
24  & $1\times10^{-6}$ & $1\times10^{-6}$ & $1\times10^{-4}$ & 62\\
120 & $3\times10^{-6}$ & $7\times10^{-7}$ & $9\times10^{-4}$ & 203\\
600 & $8\times10^{-5}$ & $2\times10^{-5}$ & $1\times10^{-2}$ & 737\\\hline
\end{tabular}
\end{table}

\paragraph{Solution.}
The starting metric is a smooth closed-form metric fitted to the static Lindquist--Wheeler cell and built from the distances to all the holes. It is also the gauge reference in the Einstein--DeTurck equations.

The Einstein--DeTurck equations \cite{HeadrickKitchenWiseman2010},
\[
 R_{\mu\nu}-\nabla_{(\mu}\xi_{\nu)}=\Lambda g_{\mu\nu},\qquad \xi^\mu=g^{\nu\rho}\bigl(\Gamma^\mu_{\nu\rho}-\bar\Gamma^\mu_{\nu\rho}\bigr),
\]
where $\bar\Gamma$ belongs to the starting metric, are imposed by least squares at scattered points of one chamber, with five to six points per scalar basis function. The derivatives are exact (automatic differentiation). The equations $\xi=0$ are added, which excludes Ricci--DeTurck solitons.

Gauss--Newton converges directly in a few steps. The 5-cell takes under a minute.
For $N=600$ the errors are multiplied by the square of the areal radius. Otherwise the least squares would see only the strongly curved vicinity of the tiny black holes and ignore the rest of the universe.

\begin{table*}[t]\centering\small
\caption{Static universes with black holes at the vertices of the regular polytopes ($\Lambda=1$, $\kappa=1$). $\alpha_e$: lapse midway between neighbours; $\alpha_{\max}$: lapse at the cell corners; $m_{\rm LW}$: Lindquist--Wheeler estimate; $r_H=\sqrt{A_H/4\pi}$; $m_{\rm SdS}$: Kottler mass with the same horizon area; other symbols as in Table~\ref{tab:ring}. Digits shown are those on which the two runs agree, to within one unit in the last place.}\label{tab:poly}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{ccccccccc}\toprule
$N$ &  $A_H$ & $r_H$ & $m_{\rm SdS}$ & $m_{\rm LW}$ & $\alpha_e/\alpha_{\max}$ & $V_3/2\pi^2$ & $L$ & $S_{\rm tot}$\\
5   &  2.8591398 & 0.476994 & 0.220409 & 0.220011 & 0.909236 & 1.519003 & 2.082566 & 3.573925\\
8   &  1.2761508 & 0.318674 & 0.153943 & 0.153817 & 0.957230 & 1.357321 & 1.827464 & 2.552302\\
16  &  0.37335 & 0.17237 & 0.085330 & 0.084919 & 0.90263 & 1.19858 & 1.274010 & 1.4934\\
24   &  0.175300 & 0.118110 & 0.0587803 & 0.058733 & 0.969969 & 1.142825 & 1.227247 & 1.05180\\
120  &  0.0080283 & 0.0252760 & 0.0126353 & 0.0126344 & 0.996240 & 1.039693 & 0.694051 & 0.240850\\
600  &  0.0003373 & 0.005181 & 0.002591 & 0.0025869 & 0.98165 & 1.0111 & 0.29075 & 0.05060\\
\end{tabular}
\end{table*}

\begin{figure*}
\includegraphics[width=\textwidth]{fig_compare.pdf}
\caption{
\label{fig:compare}
Rings (Table~\ref{tab:ring}) and polytopes (Table~\ref{tab:poly}) compared with the SEU with the same $\Lambda$ (dashed). Solid line: analytic limit of the rings for large $N$, $V_3/2\pi^2=2.26\,N^{-1/4}$ and $\alpha_e/\alpha_{\max}=1.38\,N^{-1/2}$. The volume of the rings falls below that of the SEU at $N\simeq26$ and tends to zero.
}
\end{figure*}

\paragraph{Conclusions.}

Convergent solutions passing all tests were found for every regular polytope inscribed in $S^3$ (Table~\ref{tab:poly}). The trend is towards Einstein's universe. Volume decreases and total mass increases with $N$, both towards the SEU values.  At $N=600$ the difference is about 1\%. Lapse becomes nearly uniform, but not monotonically: $\alpha_e/\alpha_{\max}=0.996$ for $N=120$ and $0.982$ for $N=600$. This is not a limit, because there are no regular polytopes with more vertices. Small $N$ corrections are large: at $N=5$ space is 52\% bigger than the SEU with the same $\Lambda$.
The Lindquist--Wheeler cell appears to be a very good approximation. Its horizon area is within 1\% for every lattice: 0.43\% (5-cell), 0.18\% (16-cell), 0.99\% (tesseract), 0.16\% (24-cell), 0.015\% (600-cell), 0.28\% (120-cell), always slightly too small.
The black holes are almost round. On the 5-cell horizon the Gauss curvature is $0.8\%$ above the mean towards the neighbours and $0.7\%$ below it towards the cell corners. For the other lattices the variation is below $0.3\%$.
At equal $N$ the ring solution (Table~\ref{tab:ring}) has more horizon entropy: $S_{\rm tot}=3.818$ against $3.574$ for the 5-cell, and $2.995$ against $2.552$ for the 16-cell. For equal $N$ the Euclidean manifold $M$ is the same, but its four-dimensional volume, $V_4=2\pi NA_H$, is not. The ring and the polytope are therefore two different Einstein metrics on the same $M$.

\paragraph{Future plans.} Stability of the solutions has not been studied here and is left for future work. In particular, the final fate of the likely unstable polytopic SEU looks mysterious. One possible outcome we can imagine is an eternal expansion without any BH mergers. The opposite case would be a collapse of the whole universe, like a time-reversed Big Bang (for numerical evolution of similar black hole lattices see \cite{BentivegnaKorzynski2012,BentivegnaKorzynski2013,BentivegnaReview2018}). It cannot leave behind a single black hole for e.g. $N=5$, because the total horizon area cannot decrease, and $5A_H\simeq14.3/\Lambda$ already exceeds the maximum area of a single black hole, $4\pi/\Lambda\simeq12.6/\Lambda$ \cite{HaywardShiromizuNakao1994}. 

\paragraph{Acknowledgments and AI disclosure.}

The idea of a polytopic Static Einstein Universe with discrete symmetries came from a brief exchange with Steve McCormick after his collinear solution was revealed \cite{McCormick}. The author, using his previous experience with holes in the SEU \cite{Odrzywolek2009}, prompted Claude Opus 5.6 in Claude Code to find a symbolic or numerical solution for the minimal tetrahedral case ($N=5$) or, if impossible, for the larger $N=8$ or $N=16$ (tesseract). After few failures, this led to a convergent numerical code for all six regular polytopes. The successful code is published as is at \url{https://github.com/VA00/Polytopic-SEU}. The article is based on the AI report, partially rewritten by the author, with further help of the AI, to make it more human-readable.

\bibliography{Vacuum_SEU}

@article{Einstein1917,
  author  = {Einstein, Albert},
  title   = {Kosmologische {B}etrachtungen zur allgemeinen {R}elativit{\"a}tstheorie},
  journal = {Sitzungsber. K{\"o}nigl. Preuss. Akad. Wiss. (Berlin)},
  volume  = {1917},
  year    = {1917},
  pages   = {142--152},
  url     = {https://ui.adsabs.harvard.edu/abs/1917SPAW.......142E}
}

@article{Tarnopolski,
  author  = {Tugay, Anatoliy and Tarnopolski, Mariusz},
  title   = {Continuous Filament Network of the Local Universe},
  journal = {Astrophys. J.},
  volume  = {952},
  pages   = {3},
  year    = {2023},
  doi     = {10.3847/1538-4357/acd9a4},
  eprint  = {2305.13771},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@book{Krasinski,
  author    = {Krasi{\'n}ski, Andrzej},
  title     = {Inhomogeneous Cosmological Models},
  publisher = {Cambridge University Press},
  address   = {Cambridge},
  year      = {1997},
  doi       = {10.1017/CBO9780511721694}
}

@article{Odrzywolek2009,
  author  = {Odrzywo{\l}ek, Andrzej},
  title   = {Holes in the static {E}instein universe and a model of the cosmological voids},
  journal = {Phys. Rev. D},
  volume  = {80},
  pages   = {103515},
  year    = {2009},
  doi     = {10.1103/PhysRevD.80.103515},
  eprint  = {0909.4198},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{Odrzywolek_3body,
  author  = {Odrzywo{\l}ek, A.},
  title   = {Generalized Three-body Problem and the Instability of the Core-halo Objects in Binary Systems},
  journal = {Acta Phys. Pol. B},
  volume  = {46},
  pages   = {2555},
  year    = {2015},
  doi     = {10.5506/APhysPolB.46.2555},
  eprint  = {1109.3314},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.SR}
}

@article{Dias2023,
  author  = {Dias, {\'O}scar J. C. and Gibbons, Gary W. and Santos, Jorge E. and Way, Benson},
  title   = {Static Black Binaries in de {S}itter Space},
  journal = {Phys. Rev. Lett.},
  volume  = {131},
  pages   = {131401},
  year    = {2023},
  doi     = {10.1103/PhysRevLett.131.131401},
  eprint  = {2303.07361},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@misc{Ozuch,
  author  = {Ozuch, Tristan},
  title   = {Positive {E}instein metrics on infinitely many four-manifolds},
  year    = {2026},
  doi     = {10.48550/arXiv.2610.08052},
  eprint  = {2610.08052},
  archivePrefix = {arXiv},
  primaryClass  = {math.DG}
}

@misc{LiSun,
  author  = {Li, Mingyang and Sun, Song},
  title   = {Compact toric {E}instein four-manifolds},
  year    = {2026},
  doi     = {10.48550/arXiv.2610.10425},
  eprint  = {2610.10425},
  archivePrefix = {arXiv},
  primaryClass  = {math.DG}
}

@misc{BroderLafuente,
  author  = {Broder, Kyle and Lafuente, Ramiro A.},
  title   = {{$T^2$}-invariant {E}instein metrics on closed 4-manifolds},
  year    = {2026},
  doi     = {10.48550/arXiv.2610.18219},
  eprint  = {2610.18219},
  archivePrefix = {arXiv},
  primaryClass  = {math.DG}
}

@misc{ChuStern,
  author  = {Chu, Adrian Chun-Pong and Stern, Daniel},
  title   = {A variational construction for {E}instein metrics on connected sums of {$S^2\times S^2$}},
  year    = {2026},
  doi     = {10.48550/arXiv.2610.29882},
  eprint  = {2610.29882},
  archivePrefix = {arXiv},
  primaryClass  = {math.DG}
}

@misc{McCormick,
  author  = {McCormick, Stephen},
  title   = {Static systems with many black holes and positive cosmological constant},
  year    = {2026},
  doi     = {10.48550/arXiv.2612.13691},
  eprint  = {2612.13691},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@book{Coxeter,
  author    = {Coxeter, H. S. M.},
  title     = {Regular Polytopes},
  edition   = {3rd},
  publisher = {Dover Publications},
  address   = {New York},
  year      = {1973},
  isbn      = {0-486-61480-8}
}

@article{Nariai1950,
  author  = {Nariai, Hidekazu},
  title   = {On Some Static Solutions of {E}instein's Gravitational Field Equations in a Spherically Symmetric Case},
  journal = {Gen. Relativ. Gravit.},
  volume  = {31},
  pages   = {951--961},
  year    = {1999},
  doi     = {10.1023/A:1026698508110},
  note    = {reprint of Sci. Rep. Tohoku Univ. 34, 160 (1950)}
}

@article{Nariai1951,
  author  = {Nariai, Hidekazu},
  title   = {On a New Cosmological Solution of {E}instein's Field Equations of Gravitation},
  journal = {Gen. Relativ. Gravit.},
  volume  = {31},
  pages   = {963--971},
  year    = {1999},
  doi     = {10.1023/A:1026602724948},
  note    = {reprint of Sci. Rep. Tohoku Univ. 35, 46 (1951)}
}

@article{Hubble1929,
  author  = {Hubble, Edwin},
  title   = {A relation between distance and radial velocity among extra-galactic nebulae},
  journal = {Proc. Natl. Acad. Sci. U.S.A.},
  volume  = {15},
  pages   = {168--173},
  year    = {1929},
  doi     = {10.1073/pnas.15.3.168}
}

@article{Eddington1930,
  author  = {Eddington, A. S.},
  title   = {On the Instability of {E}instein's Spherical World},
  journal = {Mon. Not. R. Astron. Soc.},
  volume  = {90},
  pages   = {668--678},
  year    = {1930},
  doi     = {10.1093/mnras/90.7.668}
}

@article{Lemaitre1927,
  author  = {Lema{\^\i}tre, Georges},
  title   = {A Homogeneous Universe of Constant Mass and Increasing Radius accounting for the Radial Velocity of Extra-galactic Nebulae},
  journal = {Mon. Not. R. Astron. Soc.},
  volume  = {91},
  pages   = {483--490},
  year    = {1931},
  doi     = {10.1093/mnras/91.5.483},
  note    = {translation of Ann. Soc. Sci. Bruxelles A 47, 49 (1927)}
}

@article{Gamow1956,
  author  = {Gamow, George},
  title   = {The Evolutionary Universe},
  journal = {Sci. Am.},
  volume  = {195},
  number  = {3},
  pages   = {136--156},
  year    = {1956},
  doi     = {10.1038/scientificamerican0956-136}
}

@article{Hoyle1948,
  author  = {Hoyle, F.},
  title   = {A New Model for the Expanding Universe},
  journal = {Mon. Not. R. Astron. Soc.},
  volume  = {108},
  pages   = {372--382},
  year    = {1948},
  doi     = {10.1093/mnras/108.5.372}
}

@article{HoyleSandage1956,
  author  = {Hoyle, Fred and Sandage, Allan},
  title   = {The Second-Order Term in the Redshift-Magnitude Relation},
  journal = {Publ. Astron. Soc. Pac.},
  volume  = {68},
  pages   = {301},
  year    = {1956},
  doi     = {10.1086/126942}
}

@article{Riess1998,
  author  = {Riess, Adam G. and Filippenko, Alexei V. and Challis, Peter and others},
  title   = {Observational Evidence from Supernovae for an Accelerating Universe and a Cosmological Constant},
  journal = {Astron. J.},
  volume  = {116},
  pages   = {1009--1038},
  year    = {1998},
  doi     = {10.1086/300499}
}

@article{Perlmutter1999,
  author  = {Perlmutter, S. and Aldering, G. and Goldhaber, G. and others},
  title   = {Measurements of {$\Omega$} and {$\Lambda$} from 42 High-Redshift Supernovae},
  journal = {Astrophys. J.},
  volume  = {517},
  pages   = {565--586},
  year    = {1999},
  doi     = {10.1086/307221}
}

@article{Planck2018,
  author  = {{Planck Collaboration} and Aghanim, N. and Akrami, Y. and others},
  title   = {{Planck} 2018 results. {VI}. {C}osmological parameters},
  journal = {Astron. Astrophys.},
  volume  = {641},
  pages   = {A6},
  year    = {2020},
  doi     = {10.1051/0004-6361/201833910},
  eprint  = {1807.06209},
  archivePrefix = {arXiv},
  primaryClass  = {astro-ph.CO}
}

@article{LindquistWheeler1957,
  author  = {Lindquist, Richard W. and Wheeler, John A.},
  title   = {Dynamics of a Lattice Universe by the {S}chwarzschild-Cell Method},
  journal = {Rev. Mod. Phys.},
  volume  = {29},
  pages   = {432--443},
  year    = {1957},
  doi     = {10.1103/RevModPhys.29.432}
}

@article{Kottler1918,
  author  = {Kottler, Friedrich},
  title   = {{\"U}ber die physikalischen {G}rundlagen der {E}insteinschen {G}ravitationstheorie},
  journal = {Ann. Phys. (Leipzig)},
  volume  = {361},
  pages   = {401--462},
  year    = {1918},
  doi     = {10.1002/andp.19183611402}
}

@article{DurkClifton,
  author  = {Durk, Jessie and Clifton, Timothy},
  title   = {Exact initial data for black hole universes with a cosmological constant},
  journal = {Class. Quantum Grav.},
  volume  = {34},
  pages   = {065009},
  year    = {2017},
  doi     = {10.1088/1361-6382/aa6064},
  eprint  = {1610.05635},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{Myers1941,
  author  = {Myers, S. B.},
  title   = {{R}iemannian manifolds with positive mean curvature},
  journal = {Duke Math. J.},
  volume  = {8},
  pages   = {401--404},
  year    = {1941},
  doi     = {10.1215/S0012-7094-41-00832-3}
}

@article{HeadrickKitchenWiseman2010,
  author  = {Headrick, Matthew and Kitchen, Sam and Wiseman, Toby},
  title   = {A new approach to static numerical relativity and its application to {K}aluza--{K}lein black holes},
  journal = {Class. Quantum Grav.},
  volume  = {27},
  pages   = {035002},
  year    = {2010},
  doi     = {10.1088/0264-9381/27/3/035002},
  eprint  = {0905.1822},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@book{Schlafli1901,
  author    = {Schl{\"a}fli, Ludwig},
  title     = {Theorie der vielfachen {K}ontinuit{\"a}t},
  publisher = {Birkh{\"a}user},
  address   = {Basel},
  year      = {1901},
  doi       = {10.1007/978-3-0348-5118-3},
  note      = {written 1850--1852, published posthumously}
}

@article{GibbonsHawking1979,
  author  = {Gibbons, G. W. and Hawking, S. W.},
  title   = {Classification of gravitational instanton symmetries},
  journal = {Commun. Math. Phys.},
  volume  = {66},
  pages   = {291--310},
  year    = {1979},
  doi     = {10.1007/BF01197189}
}

@article{EguchiGilkeyHanson1980,
  author  = {Eguchi, Tohru and Gilkey, Peter B. and Hanson, Andrew J.},
  title   = {Gravitation, gauge theories and differential geometry},
  journal = {Phys. Rep.},
  volume  = {66},
  pages   = {213--393},
  year    = {1980},
  doi     = {10.1016/0370-1573(80)90130-1}
}

@book{Scorpan2005,
  author    = {Scorpan, Alexandru},
  title     = {The Wild World of 4-Manifolds},
  publisher = {American Mathematical Society},
  address   = {Providence, RI},
  year      = {2005},
  isbn      = {0-8218-3749-4}
}

@article{HaywardShiromizuNakao1994,
  author  = {Hayward, Sean A. and Shiromizu, Tetsuya and Nakao, Ken-ichi},
  title   = {A cosmological constant limits the size of black holes},
  journal = {Phys. Rev. D},
  volume  = {49},
  pages   = {5080--5085},
  year    = {1994},
  doi     = {10.1103/PhysRevD.49.5080},
  eprint  = {gr-qc/9309004},
  archivePrefix = {arXiv}
}

@article{BentivegnaKorzynski2012,
  author  = {Bentivegna, Eloisa and Korzy{\'n}ski, Miko{\l}aj},
  title   = {Evolution of a periodic eight-black-hole lattice in numerical relativity},
  journal = {Class. Quantum Grav.},
  volume  = {29},
  pages   = {165007},
  year    = {2012},
  doi     = {10.1088/0264-9381/29/16/165007},
  eprint  = {1204.3568},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{BentivegnaKorzynski2013,
  author  = {Bentivegna, Eloisa and Korzy{\'n}ski, Miko{\l}aj},
  title   = {Evolution of a family of expanding cubic black-hole lattices in numerical relativity},
  journal = {Class. Quantum Grav.},
  volume  = {30},
  pages   = {235008},
  year    = {2013},
  doi     = {10.1088/0264-9381/30/23/235008},
  eprint  = {1306.4055},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

@article{BentivegnaReview2018,
  author  = {Bentivegna, Eloisa and Clifton, Timothy and Durk, Jessie and Korzy{\'n}ski, Miko{\l}aj and Rosquist, Kjell},
  title   = {Black-hole lattices as cosmological models},
  journal = {Class. Quantum Grav.},
  volume  = {35},
  pages   = {175004},
  year    = {2018},
  doi     = {10.1088/1361-6382/aac846},
  eprint  = {1801.01083},
  archivePrefix = {arXiv},
  primaryClass  = {gr-qc}
}

\end{document}